\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}
\usepackage{url}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={An improved upper bound on the codegree Turán density of the tight five-cycle},
  pdfauthor={Yiheng Fang}
}
\newcommand{\Cfive}{C_5^3}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{plain}
\newtheorem{corollary}[theorem]{Corollary}

\title{An improved upper bound on the codegree Tur\'an density of the tight five-cycle}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
The tight five-cycle is among the shortest tight cycles in
three-uniform hypergraphs whose codegree Tur\'an density remains undetermined.
We prove that every sufficiently large three-uniform hypergraph with minimum
pair codegree at least \(0.39045\) times its order contains a tight five-cycle,
improving the previous upper bound of \(0.3993\). The proof combines
minimum-codegree inequalities and weighted link inequalities in an exact
seven-vertex certificate. For cycle-free sequences whose pair neighborhoods
are approximable on average by a bounded number of sets, we obtain the
asymptotic bound \(1/3\), sharp when three sets are allowed, and cyclic
stability at that threshold. For cycle-free sequences with
minimum codegree at least \((1/3-o(1))n\), we characterize cyclic stability
by vanishing neighborhood discrepancy and by vanishing densities of two
specified configurations. In a cycle-free sequence, a link containing
almost all pairs across a cut with one side of size \((1/3+o(1))n\)
also gives the sharp bound \(1/3\).
At that threshold, the cut reduces cyclic stability to the density of
internal triples in a two-part residual problem.
\end{abstract}

\vspace{4pt}

\section{Introduction}\label{sec:intro}

How large a minimum pair codegree forces a tight cycle in a three-uniform
hypergraph depends on the length of the cycle. A balanced three-part
construction avoids every tight cycle of length indivisible by three while
giving each pair roughly a third of the vertices as neighbors. This
construction is extremal for several longer lengths, including ten, thirteen,
and sixteen \cite[Example~1.1 and Theorem~1.2]{piga}. The five-cycle is
among the remaining short cases \cite[Section~1]{marong}.

For a \(3\)-graph \(H=(V,E)\) on \(n\) vertices, let
\(N(x,y)=\{z:xyz\in E\}\) and \(d=\delta_2(H)=\min_{x\ne y}|N(x,y)|\).
We set \(N(x,x)=\varnothing\) and use \(xyz\) for the unordered triple on
three distinct vertices. The tight cycle \(C_\ell^3\) has vertex set
\(\mathbb Z/\ell\mathbb Z\) and edges \(\{i,i+1,i+2\}\).
Throughout, free means \(\Cfive\)-free as a subgraph. The codegree
Tur\'an density \(\gamma(\Cfive)\) is the limit of the maximum of \(d/n\)
over free \(n\)-vertex hosts, which exists by Mubayi and Zhao
\cite[Proposition~1.2]{mubayizhao}.
Wu \cite{wu} determined the finite positive-codegree threshold for the
same cycle, with limiting density \(1/2\). That parameter takes the
minimum over pairs contained in an edge. Wu analyzes the allowable
completions of pairs in small configurations. Here the codegree
hypothesis applies even to a marked pair absent from all triples
of its sampled root graph.

\begin{theorem}\label{thm:bound}
There is an \(n_0\) such that every free \(n\)-vertex \(3\)-graph with
\(n\ge n_0\) satisfies \(d<0.39045n\). In particular,
\(\frac13\le\gamma(\Cfive)\le0.39045\).
\end{theorem}

The previous flag-algebra bound of Balogh, Clemen, and Lidick\'y was
\(0.3993\) \cite[Section~3.17]{bcl}. To improve it we encode the minimum
codegree after conditioning on a marked pair, combine those inequalities
with quadratic forms and weighted link inequalities, and certify a strictly
negative score on every free seven-vertex graph. Two of the link inequalities
are Graham's inequality for the ordinary Tur\'an problem and its relaxation
\cite[Lemma~4]{graham}. The exact arithmetic and the passage from seven
vertices to the whole graph are given in Sections~\ref{sec:methods}
and~\ref{sec:bound}.

A \emph{cyclic} \(3\)-graph on three cyclically ordered parts consists of
all triples with two vertices in one part and one in its successor. Let
\(\Delta(H)\) be the minimum number of triple additions and deletions to a
cyclic graph whose part sizes differ by at most one. For \(k\ge1\) define
\[
 \rho_k(H)=n^{-3}\min_{S_1,\ldots,S_k\subseteq V}
 \sum_{(x,y)\in V^2}\min_{1\le j\le k}|N(x,y)\triangle S_j|.
\]
In a free sequence with \(\rho_k(H)\to0\) for a fixed \(k\), we prove
\(\limsup d/n\le1/3\), with equality attainable for \(k\ge3\).
If additionally \(\liminf d/n\ge1/3\), then \(\Delta(H)=o(n^3)\).
The finite estimates in Theorem~\ref{thm:template} come from an exact
classification of the extremal weighted templates.

Put \(F=\{uva,uvb,uvc,abc\}\) on five distinct labels and
\(F^+=F\cup\{zab,zac\}\) on six. For a fixed \(3\)-graph \(Q\) let
\(t(Q)=\operatorname{inj}(Q,H)/n^{|V(Q)|}\), where \(\operatorname{inj}\)
counts labeled edge-preserving injections. Let \(J(H)\) count ordered
distinct \((x,y,a,b,c,z)\) with \(xab,yab,xcz\in E\) and \(ycz\notin E\).
For free sequences with \(\liminf d/n\ge1/3\), the next result identifies
three local counting tests for cyclic stability.

\begin{theorem}\label{thm:equiv}
For any free sequence with \(n\to\infty\) and \(\liminf d/n\ge1/3\),
the following five conditions are equivalent:
\[
 J(H)=o(n^6),\qquad t(F)\to0,\qquad t(F^+)\to0,\qquad
 \Delta(H)=o(n^3),\qquad \rho_3(H)\to0 .
\]
Each implies \(d/n\to1/3\).
\end{theorem}

Fixed-size sampling transfers the independent-neighborhood stability
theorem of Falgas-Ravry, Marchant, Pikhurko, and Vaughan
\cite[Theorem~2]{frmpv} to the implication from \(t(F)\to0\).
The reverse test from \(t(F^+)\to0\) uses two replacements of a stem
vertex in a copy of \(F\). Separately, an estimate for the size of \(J\)
in arbitrary free hosts follows from Razborov's ordinary edge-density
bound \cite[Section~6.3]{razborov}.

We also prove that \(\limsup d/n\le1/3\) for free sequences admitting a
vertex whose link is missing only \(o(n^2)\) pairs across a cut with one
side of size \((1/3+o(1))n\). If also \(\liminf d/n\ge1/3\), that cut
leaves a two-part problem in which cyclic stability is equivalent to
sparsity of one internal signature (Theorem~\ref{thm:crossing}).
Establishing vanishing \(F^+\) density for every free sequence with
\(\liminf d/n\ge1/3\) would give the unrestricted equality and cyclic
stability by Theorem~\ref{thm:equiv}.

\section{Methods}\label{sec:methods}

\subsection{Conditioning on roots and weighted links}\label{sec:rows}
Fix \(A=39045\) and \(B=100000\). Write \(e(i,j,k)\) for the edge
indicator, with value zero on coincident vertices, and
\(L(ij,z)=Be(i,j,z)-A\). If \(d\ge An/B\), conditioning on \(r\le6\)
distinct roots including \(i,j\) leaves at least \(d-r+2\) completions
of \(ij\) outside the roots. A uniform outsider \(z\) then satisfies
\begin{equation}\label{eq:root}
 \E L(ij,z)\ge B(d-r+2)/(n-r)-A\ge-2B(r-2)/n
 \qquad(n\ge14).
\end{equation}
A marked type is an isomorphism class of a \(k\)-vertex \(3\)-graph
with an unordered pair distinguished, for \(k=5\) or \(6\).
For each type, sum \(L(ij,z)\) over all deletions \(z\) and all pairs
\(ij\) of that type in the remaining graph. By \eqref{eq:root},
the expected value of this row on a uniform \((k+1)\)-set is
at least \(-O(1/n)\).

For distinct \(x,a\) put
\[
 f(x,a;b,c)=e(x,a,b)+e(x,a,c)+3e(x,b,c)+6e(a,b,c).
\]
For \(j\in\{0,1,2,3\}\) let \(K_j(b,c)\) and \(D_j(b,c)\)
indicate membership of \(f(x,a;b,c)\) in the following sets:
\[
\begin{array}{c|cc}
 j & K_j & D_j\\ \hline
 0 & \{11\} & \{2,8\}\\
 1 & \{11\} & \{2\}\\
 2 & \{10\} & \{0,2,3,6\}\\
 3 & \{10,11\} & \{0,1,2,3,6\}
\end{array}
\]
For outsiders \(b,c,d\), the condition \(K_j(b,c)=K_j(b,d)=1\)
implies \(D_j(c,d)=1\). For distinct \(b,c,d\), this is the
finite test of the \(2^{10}\) five-vertex masks in
Appendix~\ref{app:certificate}. If \(c=d\), then
\(f(x,a;c,c)=2e(x,a,c)\) lies in \(\{0,2\}\).
Both values are accepted by \(D_2,D_3\). For \(j=0,1\),
\(K_j(b,c)=1\) forces all four triples, so \(f(x,a;c,c)=2\).
If \(b=c\) or \(b=d\), one of the \(K_j\) factors vanishes.

For nonnegative weights \(u_b\) on the outsiders and a fixed \(j\),
write \(K=K_j,D=D_j\), \(s_b=\sum_d u_d K(b,d)\) and
\(m_c=\sum_d u_d D(c,d)\). On terms with \(u_bu_c K(b,c)>0\)
both \(s_b,s_c\) are positive, and the implication gives \(m_c\ge s_b\).
By symmetry and \(s_b/s_c+s_c/s_b\ge2\),
\begin{equation}\label{eq:link}
 \sum_{b,c}u_bu_cK(b,c)
 \le \sum_{u_bu_cK(b,c)>0}u_bu_cK(b,c)\frac{s_b}{s_c}
 \le \sum_c u_cm_c=\sum_{b,c}u_bu_cD(b,c).
\end{equation}
The second inequality follows by using \(m_c\ge s_b\) and summing over
\(b\) with \(\sum_b u_bK(b,c)=s_c\), then including the remaining
nonnegative terms. The case \(j=1\) is Graham's weighted link
inequality \cite[Lemma~4, equation~(2)]{graham}. Here \(K_1\) detects
the complete \(3\)-graph on \(x,a,b,c\), and \(D_1\) requires
\(xab,xac\) and excludes \(xbc,abc\). Allowing \(abc\) gives \(D_0\)
and the stated relaxation.

For the other six-vertex rows, the integrands and the choice of
roots are in Appendix~\ref{app:certificate}. Fix the ordered roots
of an integrand and first draw its remaining slots independently and
uniformly from the complement. The products of two copies of a flag
score then have square expectations. An additional independent
factor \(L\), when present, lowers that expectation by at most
\(O(1/n)\) by \eqref{eq:root} and boundedness. For the products of
pair factors, each independent \(1-e\) has nonnegative expectation
and each negative expectation of \(L\) has size \(O(1/n)\).
The product is therefore bounded below by \(-O(1/n)\) in this case
as well. Finally, the link rows have nonnegative expectation by
\eqref{eq:link} with the weights given by their flag scores
on the four fixed roots.

All these integrands are bounded by constants independent of \(n\).
Conditioning the free slots to be distinct changes the expectation
of an integrand of absolute value at most \(M_0\) by at most
\(2M_0\binom{7}{2}/(n-6)\), using the union bound on collisions.
The sum over orders and each fixed row normalization preserve the
\(-O(1/n)\) lower bound. Lifting a six-vertex row to the sum of its
values over the seven vertex deletions multiplies its expectation
by seven, since each deletion of a uniform labeled seven-vertex
sample has the uniform six-vertex sample law.

\subsection{Exact arithmetic}
To find the certificate, linear programming seeks nonnegative row
multipliers and a margin \(\eta>0\) such that the weighted score is at most
\(-\eta\) on each free seven-vertex graph. The numerical search adds
constraints from the highest-scoring graphs and refits the weights.
The final integer table was obtained by rescaling and rounding the
multipliers from a nearby rational threshold, followed by evaluation at
\(39045/100000\). The cycle condition restricts the catalog and
certifies the four weighted link inequalities. The expectation bounds
and the exhaustive integer check make the proof independent of the
numerical solver tolerances.

The certificate uses Boolean edge masks and integer arithmetic. Its table,
exact checker, and local enumeration scripts accompany the paper. The
enumeration loops and coefficient conventions are detailed in
Appendix~\ref{app:certificate}.

\section{Results}\label{sec:results}

\subsection{The unrestricted upper bound}\label{sec:bound}

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
Take \(A/B=39045/100000\) and suppose \(d\ge An/B\). The seven-vertex
score \(S\) is the nonnegative combination of lifted six-vertex rows and
marked six-root rows specified in Appendix~\ref{app:certificate}. On every
free seven-vertex \(3\)-graph the exact check gives
\[
 S\le -201269828325027574800000.
\]
Every free seven-vertex graph occurs in the scan: label a six-vertex
deletion canonically, then use the link of the deleted vertex to
recover the graph. The score is invariant under relabeling.
For an induced seven-set chosen uniformly from \(H\), every constituent
row has expectation at least \(-O(1/n)\) by Section~\ref{sec:rows}.
The number of rows and their coefficients are fixed, so \(\E S\ge-C/n\)
for a constant \(C\) independent of \(H,n\). Every sample is free.
These bounds contradict one another for all sufficiently large \(n\).

For the lower bound use the balanced cyclic construction of
\cite[Example~1.1]{piga}. Label its parts \(0,1,2\) in successor order.
The label sum of an edge is \(1\bmod 3\). The five windows of a cycle
would have total label sum \(5\bmod 3\), although each label is counted
three times. Each distinct pair has one completion class with at most
one endpoint removed, so \(d\ge\lfloor n/3\rfloor-1\). The same
completion classes give \(\rho_3=O(1/n)\), since the distinct pairs
cost at most one error each and the \(n\) diagonal pairs cost at most \(n\)
errors each.
\end{proof}

\subsection{A discrepancy bound from the edge density}\label{sec:discrepancy}

\begin{corollary}\label{cor:disc}
Every free \(n\)-vertex \(3\)-graph with \(n\ge5\) satisfies
\(J(H)\le0.0548262225n^6\).
\end{corollary}

\begin{proof}
Let \(W(x,a,b)\) be the edge indicator, with value zero on repetitions,
and use independent uniform vertices in expectations. Put
\[
 s_x=\E_{a,b}W(x,a,b),\qquad p=\E_xs_x,\qquad
 \sigma^2=\operatorname{Var}(s_x),\qquad
 q_{xy}=\E_{a,b}W(x,a,b)W(y,a,b).
\]
Allowing collisions, symmetrizing in \(x,y\), and completing the square give
\begin{align*}
 J(H)/n^6
 &\le \E_{x,y}\big[q_{xy}(s_x-q_{xy})\big]\\
 &=\E_{x,y}\big[q_{xy}((s_x+s_y)/2-q_{xy})\big]\\
 &\le \E_{x,y}[(s_x+s_y)^2]/16=p^2/4+\sigma^2/8.
\end{align*}
Write \(K=0.4683\). For every probability weighting \(\mu\) of \(V\),
\(\E_{\mu^3}W\le K\). Indeed, replace vertices by classes whose relative
sizes converge to their weights and take triples projecting to edges.
Each pair of positions in \(\Cfive\) shares an edge, so a copy in a
blow-up would project injectively to a copy in \(H\). The densities of
these free blow-ups tend to \(\E_{\mu^3}W\), and Razborov bounds their
limiting density by \(K\) \cite[Section~6.3]{razborov}.

Take \(f_x=s_x-p\) and \(\mu(x)=(1+f_x)/n\). The linear terms in the
expansion of \(\E[W(x,y,z)(1+f_x)(1+f_y)(1+f_z)]\) sum to \(3\sigma^2\).
For a product of \(r=2\) or \(3\) distinct coordinate factors,
centering and independence give
\[
 \left|\E[W\textstyle\prod f_i]\right|
 =\left|\E[(W-\tfrac12)\textstyle\prod f_i]\right|
 \le \tfrac12(\E|f_x|)^r\le \tfrac12\sigma^2 .
\]
Thus \(p+\sigma^2\le K\). For \(p\ge1/4\), the bound
\(p^2/4+(K-p)/8\) is increasing up to \(K\), so it is at most \(K^2/4\).
For \(p\le1/4\), use \(\sigma^2\le p(1-p)\) to get at most
\((p^2+p)/8\le5/128<K^2/4\). The claim follows since \(K^2/4=0.0548262225\).
\end{proof}

\subsection{Weighted templates and neighborhood approximation}\label{sec:template}
A weighted template on a nonempty finite label set \(I\) specifies
permitted three-element multisets of labels and positive weights
\(w_i\) with \(\sum_i w_i=1\). It is free if every cyclic five-letter
word, with repetitions allowed, has a forbidden three-letter window.
Write \(N_T(i,j)\) for the labels \(h\) with \(ijh\) permitted, and put
\(b=\min_{i,j}w(N_T(i,j))\), including diagonal pairs.

\begin{theorem}\label{thm:template}
Every free weighted template has \(b\le1/3\). Equality holds precisely
for a cyclically ordered partition into three blocks of weight \(1/3\),
with permitted multisets consisting of two labels in one block and one
in its successor.

For every free \(H\) on \(n\ge5\) vertices and every \(k\ge1\), put
\(M=2^k\), \(\tau=\max\{2/n,(60\rho_k(H))^{1/3}\}\), and
\(a=(1/3-d/n)_++(M+1)\tau\), where \(s_+=\max(s,0)\).
Then
\[
 d/n\le 1/3+(M+1)\tau,\qquad
 \Delta(H)/n^3\le20(M+1)!\,a .
\]
\end{theorem}

\begin{proof}
Put an arc \(i\to j\) on distinct labels when \(iij\) is permitted.
Write \(O_i,P_i\) for the out- and in-neighbors and
\(U_i=I\setminus(O_i\cup P_i)\). The word \(iiiii\) forbids \(iii\),
and \(iijij\) excludes opposite arcs. For an arc \(i\to j\), the
words \(iijih\) and \(ijihh\) exclude a completion \(h\notin\{i,j\}\)
in \(O_i\) and \(P_i\), respectively. Since \(i\in U_i\) and \(j\)
cannot complete \(ij\), we have \(N_T(i,j)\subseteq U_i\).

If \(b>0\), then \(w(O_i)\ge b\) for all \(i\) by the diagonal
condition. An arc out of \(i\) gives \(w(U_i)\ge b\), so
\(w(P_i)\le1-2b\). Each arc contributes \(w_iw_j\) to both
weighted degree sums, giving \(b\le1-2b\). The bound holds for
\(b=0\) as well.

At equality, positive weights give
\(w(O_i)=w(P_i)=w(U_i)=1/3\), and \(N_T(i,j)=U_i\) on arcs.
The endpoints of any directed path \(i\to j\to h\) must be adjacent.
Otherwise \(h\in U_i\), and \(iijhj\) would be supported.
Also \(U_i\cap U_j=\varnothing\) on every arc \(i\to j\).
If \(h\) lay in this intersection, take an arc \(h\to t\).
The windows of \(ijhth\) would be permitted because
\(h\in U_i\), \(i,j\in U_h\), and \(hht\) is permitted.

Following arcs in the finite digraph gives a directed cycle.
On a shortest directed cycle of length at least four, the adjacency
of the first and third vertices either shortens the cycle or gives
a directed triangle. Choose a directed triangle \(i\to j\to h\to i\).
Its three neutral sets partition \(I\) because they are disjoint
and each has weight \(1/3\). No two elements of \(U_i\) are adjacent
since they have common neutral label \(i\). Consequently \(U_a=U_i\)
for all \(a\in U_i\) by containment and equality of weights.
The same applies to \(U_j,U_h\). Distinct blocks are completely
adjacent. For \(b'\in U_j\) the arc is \(i\to b'\), since
\(b'\to i\to j\) would end in its starting block. For \(a'\in U_i\)
the arc is \(a'\to b'\), since \(i\to b'\to a'\) would end in
its starting block. Opposite arcs rule out a return to the
starting vertex in these arguments. Rotating gives the other block
directions. The equalities \(N_T(a',b')=U_{a'}\) give exactly
the claimed two-block multisets and exclude multisets on three
distinct blocks. If \(abc\) were permitted inside a block,
then \(yabca\), with \(y\) from its successor, would be supported.
Conversely the cyclic template gives one completion block per pair,
and the modulo-three argument of Theorem~\ref{thm:bound} gives
freeness on words with repeated labels as well.

For the quantitative claims, put \(\rho=\rho_k(H)\). Partition \(V\)
by membership in minimizing sets \(S_1,\dots,S_k\). On \(V^3\) with
uniform product measure let \(W\) be the edge indicator and \(P_i\)
the operator averaging coordinate \(i\) within its part.
Replacing each third-coordinate section of \(W\) by its nearest
\(\ind_{S_j}\) produces a \(P_3\)-fixed function at \(L^1\)-distance
\(\rho\). Contraction gives \(\|W-P_3W\|_1\le2\rho\), and symmetry
gives this for \(P_1,P_2\) as well. Telescoping yields
\(\|W-P_1P_2P_3W\|_1\le6\rho\). Round the symmetric cell means
at \(1/2\) to obtain a template. On a cell of mean \(p\), rounding
costs \(\min(p,1-p)\le2p(1-p)\), so the template disagrees with
\(W\) on at most \(6\rho\) of the ordered triples.

Discard the parts of weight less than \(\tau\), of total weight
\(u\le M\tau\). If they exhaust \(V\), then \(M\tau\ge1\) and both
bounds follow from \(d\le n\) and \(\Delta(H)\le n^3\).
Otherwise every retained part has at least two vertices.
On any retained cell the conditional disagreement is at most
\(6\rho/\tau^3\le1/10\). A supported cyclic five-letter word would
then give all five windows as edges with probability at least \(1/2\)
under independent choices in the indicated parts. Any two positions
lie together in a window, so such an outcome would be a copy of
\(\Cfive\). Thus the retained template is free.

Let \(b\) be its minimum codegree with the weights renormalized.
For each pair of retained parts, the event that two independent
uniform vertices lie in the indicated parts and are distinct has
probability at least \(\tau^2/2\), also when the parts coincide.
Conditional on this event, the disagreement after drawing a third
uniform vertex is at most \(12\rho/\tau^2\le\tau/5\).
Taking a pair of parts attaining \(b\) gives
\begin{equation}\label{eq:rounded-degree}
 d/n\le(1-u)b+u+\tau/5\le 1/3+(M+1)\tau .
\end{equation}

Put \(D=(M+1)!\). If \(a\ge1/(6D)\), the edit bound follows from
\(\Delta(H)\le n^3\). Otherwise \eqref{eq:rounded-degree} gives
\(b\ge1/3-a\). On the retained \(m\le M\) labels consider the
polytope of all nonnegative weights summing to one and
\(0\le t\le w(N_T(i,j))\) for every pair. Restricting to the
positive support gives \(t\le1/3\). Each vertex has a common
coordinate denominator at most \((m+1)!\), by Cramer's rule and
expansion of the determinant of \(m+1\) independent tight equations
with coefficients in \(\{0,1,-1\}\).
Every point is a convex combination of vertices: when the tight
constraints lack full rank, intersect a line in their null direction
with the boundary in both directions and iterate at the two endpoints,
where the tight rank increases.

In such a decomposition of \((w,b)\), vertices with \(t<1/3\)
have \(t\le1/3-1/(3D)\) and so receive total mass at most \(3Da\).
Renormalizing the remaining mass gives \((w^*,1/3)\) with
\(\|w-w^*\|_1\le6Da\). The equality classification on its positive
support merges the corresponding parts into three blocks.
Discarding the parts of zero \(w^*\) removes at most an additional
\(\|w-w^*\|_1\) fraction. The sizes of the three blocks differ from
\((1-u)n/3\) by deviations with summed absolute values at most
\(n\|w-w^*\|_1\). Relative to any three balanced target sizes summing
to \(n\), release the excess vertices, at most \(n\|w-w^*\|_1+3\),
and then fill the deficient blocks using the released and discarded
vertices. On triples of vertices keeping their blocks, the rounding
cost is at most \(6\rho n^3\). The remaining triples affected number
at most \((u+2\|w-w^*\|_1+3/n)n^3\).
As \(u,\rho\le a\) and \(3/n\le3a/2\), their sum is at most
\(20Da n^3\).
\end{proof}

\subsection{Equivalent tests for cyclic stability}\label{sec:equiv}
Here \((n)_r=n(n-1)\cdots(n-r+1)\) for \(n\ge r\).
Assume throughout this subsection that \(n\to\infty\) and
\(\liminf d/n\ge1/3\).

\subsubsection{Discrepancy, edit distance, and sampling}\label{sec:sampling}

For \(p,q\in V^2\), sum \(|N(p)\cap N(q)|\,|N(p)\triangle N(q)|\). Splitting the difference into
its two directions gives twice the count \(J\), with an additional contribution of at most
\(30n^5\) from assignments with two coinciding positions. If \(J=o(n^6)\), choose
\(\theta\downarrow0\) slowly enough that only \(o(n^4)\) comparisons have both intersection and
symmetric difference greater than \(\theta n\). All but \(o(n^2)\) distinct ordered pairs
participate in \(o(n^2)\) such comparisons, with a common bound. Among these pairs choose a
maximal list of neighborhoods whose pairwise differences are greater than \(\theta n\) and
intersections at most \(\theta n\). Four would have union at least \(4d-6\theta n>n\) for large
\(n\). By maximality each other eligible pair is either within \(\theta n\) of one of the at most
three representatives or makes a bad comparison with one of them. The latter pairs number
\(o(n^2)\). Repeating representatives or adding empty sets if necessary gives \(\rho_3=o(1)\).
Theorem~\ref{thm:template} now gives \(\Delta=o(n^3)\) and \(d/n\to1/3\).

Theorem~\ref{thm:template} also applies whenever \(\rho_3=o(1)\) is assumed directly. A pair in a
balanced cyclic 3-graph has exactly one completion class, omitting its endpoints. Therefore the
graph has no \(F\) or \(F^+\), and intersecting pair neighborhoods entail the same completion
class, ruling out \(J\) on distinct labels. Each of the three counts on \(r\) labels changes by at
most \(36n^{r-3}\) under one triple edit, by choosing one of at most six tested triples and
assigning its three slots. Hence \(\Delta=o(n^3)\) implies the three vanishing conditions.
Deleting the label \(z\) gives \(t(F^+)\le t(F)\), and the matched-copy argument below gives
\(t(F^+)\to0\Rightarrow t(F)\to0\).

To show \(t(F)\to0\Rightarrow J=o(n^6)\), fix a sample size \(s\ge6\) and draw \(s\) independent
uniform slots. Condition on two distinct pair values. Their completion count \(X\) among the
remaining slots has independent Bernoulli summands. For any fixed \(0<\delta<1/3\), for
sufficiently large \(s\) and then sufficiently large \(n\), its mean \(\mu\) satisfies
\(\mu-(1/3-\delta)s\ge\delta s/3\). Using \(1-e^{-h}\ge h-h^2/2\) and \(\mathbb E
e^{-hX}\le\exp(-\mu(1-e^{-h}))\) with \(h=\delta/3\) and \(\mu\le s\) bounds the lower-tail
probability by \(\exp(-\delta^2s/18)\). The union bound costs at most \(s^2\), and conditioning on
all slots distinct changes the resulting probability bound by \(o(1)\) as \(n\to\infty\) at fixed
\(s\). A uniform induced \(s\)-set contains an expected \((s)_5n^5t(F)/(n)_5=o(1)\) labeled copies
at fixed \(s\), so it is \(F\)-free with probability \(1-o(1)\).

Given \(\varepsilon>0\), choose \(\delta\) and the minimum sample size from
\cite[Theorem~2]{frmpv} for edit distance at most \(\varepsilon\binom{s}{3}\), and decrease
\(\delta\) below \(1/3\) if needed. On the good sample event, the edit bound gives
\(J(H[S])\le36\varepsilon\binom{s}{3}s^3\). On other samples use \(J(H[S])\le(s)_6\), where
\((s)_6=s(s-1)\cdots(s-5)\). Taking expectations in \(\mathbb E[J(H[S])/(s)_6]=J(H)/(n)_6\), first
letting \(n\to\infty\) and then \(s\to\infty\), gives \(\limsup J(H)/n^6\le6\varepsilon\). Since
\(\varepsilon\) is arbitrary this proves the last implication.

\subsubsection{The implication from \(t(F^+)\to0\)}\label{sec:matched}

Assume \(n\to\infty\), \(\liminf d/n\ge1/3\) and \(t(F^+)\to0\). An ordered leaf is an ordered
edge \(abc\), and a stem is an ordered pair \(uv\) disjoint from the leaf with all three stem
triples present. For each leaf, let \(m\) count its stems, \(r\) count vertices completing at
least two leaf pairs, and \(s\) count vertices completing zero. Let \(R\) count the choices of a
stem and a vertex completing at least two leaf pairs outside the resulting five vertices. For each
such choice the completed pairs have a common leaf vertex. In each orbit of the six leaf orders,
at least two orders put such a common vertex first, so \(\sum R\le 3n^6t(F^+)\). Summing over
ordered leaves gives \(\sum mr\le \sum R+2\sum m=o(n^6)\), since only the two stem vertices can be
counted in \(mr\) but excluded from \(R\). The sum of the three leaf codegrees is at least \(3d\)
and at most \(n-s+2r\). Therefore \(\sum ms\le(n-3d)_+\sum m+2\sum mr=o(n^6)\).

For a fixed leaf, the number \(b\) of its stems with an endpoint completing zero pairs is at most
\(\min(m,2ns)\). Hence \((\sum b)^2\le n^3\sum b^2\le2n^4\sum ms=o(n^{10})\). If both endpoints
complete leaf pairs and some such pair at \(u\) differs from one at \(v\), relabel so the edges
are \(uab,vbc\). Then \((u,a,b,c,v)\) is a tight five-cycle. Consequently all but \(o(n^5)\)
ordered copies of \(F\) are matched, meaning each stem end completes exactly one leaf pair and the
pairs coincide.

Call a set of distinct vertices good if its induced graph is free, every copy of \(F\) in it is
matched and every vertex in the set outside each such copy completes exactly one of that copy's
three leaf pairs. For a uniform ordered distinct seven-tuple, failure has probability \(o(1)\).
The unmatched ordered copies give \(o(n^5)\) bad five-tuples, and \(\sum R+\sum ms=o(n^6)\) bounds
the relevant bad six-tuples. For each type of failure, take the union over the bounded number of
position choices.

\begin{equation}\label{eq:matched-density}
 \sum_{\text{ordered leaves}}(R+ms)=o(n^6).
\end{equation}
Suppose \(t(F)\) stays bounded away from zero along a subsequence. By permuting the leaf order,
the matched copies with common pair \(ab\) then have density \(p\) bounded away from zero when
normalized by \(n^5\). Their induced graph \(M\) on \(a,b,u,v,c\) consists of the four triples on
\(a,b,u,v\) and the two triples \(abc,uvc\). For a given ordered leaf form the ordinary graph of
its \(M\)-stems. In that graph discard as sample choices the ordered edges with at least one
endpoint of degree less than \(pn/4\). At most \(2n(pn/4)\) choices are discarded per leaf, hence
at least \(pn^5/2\) choices survive in total. Sample uniformly from them. Choose \(u'\ne u\)
uniformly among the original neighbors of \(v\) in the stem graph, and choose \(v'\ne v\)
uniformly among the original neighbors of \(u\). Draw the two replacements independently. They are
distinct from the five initial vertices. Each draw has at least \(pn/4-1\) choices. Finally choose
\(w\) uniformly outside the union of all chosen vertices, a set of at most seven. Each of the
ordered seven-tuples \(M,u',w\) and \(M,v',w\) has mass at any fixed assignment at most
\begin{equation}\label{eq:marginals}
 \frac{2}{pn^5(pn/4-1)(n-7)}=O(n^{-7}).
\end{equation}
along this subsequence. For either marginal, first condition on the specified original five
vertices and the specified replacement. The omitted replacement has probabilities summing to one
conditional on these choices, and for each of its possible values the conditional probability of
the specified \(w\) is at most \(1/(n-7)\). Thus the displayed bound holds even when the
replacements can coincide. The two marginals are both good with probability \(1-o(1)\) by a union
bound.

Give weight two to pairs \(ab,uv\), weight one to \(au,av,bu,bv\) and weight three to \(uu',vv'\).
If both seven-tuples are good, the weight of pairs completed by \(w\) is at most four. The
following enumeration, implemented in \texttt{check\_matched.py}, verifies this claim. Start with
\(M\), then impose the induced graph \(M\) on the second five-set with \(u'\) replacing \(u\),
including the absent triples. The only unspecified core triples contain both \(u,u'\), with third
vertex in \(\{a,b,v,c\}\). Check all \(2^4\) settings by the goodness predicate. Only the setting
with all four absent survives. Enumerate all \(2^{15}\) links of \(w\) to the six roots and retain
just the good seven-tuples. Of these 33 links, project those containing \(uu'\) onto the pairs of
the original five roots. Swap \(u,v\) in this list to test completion of \(vv'\). For each of the
\(2^{10}\) links of \(w\) to the original five roots, retain it if the six vertices are good.
Count the first six pairs with their weights and add three for each of the two projection lists
containing the link. Exactly 17 links are retained and the largest score is four. To test
goodness, enumerate every five-set, every choice of its three leaf vertices, and each outside
vertex. Test freeness by every ordered five-tuple of distinct vertices and its five windows. A
candidate leaf and stem trigger the tests precisely when the leaf triple and all three stem
triples occur.

On bad tuples the weight is at most 14. Its expectation is at most \(4+o(1)\). On the other hand
conditional on the choices before \(w\), every pair has at least \(d-7\) completions among the
possible values of \(w\), so the expectation is at least \(14(d-7)/n\ge14/3-o(1)\). This
contradiction proves \(t(F)\to0\).

\subsection{A nearly complete crossing link}\label{sec:crossing}
For a vertex \(x\), let \(L_x\) be the graph on \(V\setminus\{x\}\)
in which \(ab\) is an edge when \(xab\in E(H)\). For an induced
subgraph on \(W\) write \(H[W]\), and write \(e(Q)\) for the number
of edges of a graph or hypergraph \(Q\). A signature such as \(AAT\)
specifies the parts meeting a triple, with multiplicity.

\begin{theorem}\label{thm:crossing}
Let \(H\) be a free sequence with \(n\to\infty\). Suppose there is a
vertex \(x\) and a partition \(V\setminus\{x\}=A\sqcup B\) with
\(|A|/n\to1/3\) and only \(o(n^2)\) missing pairs of \(A\times B\)
in \(L_x\). Then \(\limsup d/n\le1/3\), and the bound is attained
asymptotically in this class.

If also \(\liminf d/n\ge1/3\), then \(d/n\to1/3\) and there is a
split \(B=T\sqcup U\) with \(|T|,|U|=n/3+o(n)\).
The signatures \(AAT,AUU\) each lack \(o(n^3)\) possible triples.
All other signatures meeting \(A\) on \(V\setminus\{x\}\), and
\(UUU\), have \(o(n^3)\) edges each. All but \(o(n^2)\) distinct
pairs in \(B\) meeting \(T\) have codegree at least \(n/3-r_n\)
in \(H[B]\), for some nonnegative \(r_n=o(n)\). Moreover,
\[
 e(H[T])=o(n^3)\quad\Longleftrightarrow\quad
 t(F^+)\to0\quad\Longleftrightarrow\quad\Delta(H)=o(n^3).
\]

Vanishing \(t(F^+)\) in every sequence satisfying both hypotheses
is equivalent to the following assertion. Every free sequence \(G\)
on \(T\sqcup U\) with \(|T|=|U|=m\to\infty\), \(e(G[U])=0\), and
codegree at least \(m-r_m\) at every distinct pair meeting \(T\),
for some nonnegative \(r_m=o(m)\), satisfies \(e(G[T])=o(m^3)\).
\end{theorem}

\begin{proof}
First assume \(\liminf d/n\ge1/3\).

\paragraph{Cross pairs.} For \(a\in A,b\in B\), put \(\alpha=|N_H(ab)\cap A|\), \(\beta=|N_H(ab)\cap B|\). If \(a'\in N_H(ab)\cap A\), \(b'\in N_H(ab)\cap B\), then the order \(x,a',b,a,b'\) would be a five-cycle unless at least one of \(a'b,a'b',ab'\) is absent from \(L_x\). Each missing cross pair occurs in each of the three roles at most \(n^2\) times. Hence \(\sum_{a,b}\alpha\beta=o(n^4)\). As \(\alpha+\beta\ge d-1\), all but \(o(n^2)\) pairs have \(\min(\alpha,\beta)=o(n)\) with a common bound, by choosing a threshold tending to zero sufficiently slowly. Call the latter pairs good. For large \(n\) a good pair is of exactly one kind. A high pair has \(\beta=o(n)\), and then \(\alpha\ge |A|-o(n)\). A low pair has \(\alpha=o(n)\).

\paragraph{Splitting \(B\).} All but \(o(n)\) vertices \(b\in B\) have only \(o(n)\) nongood pairs \(ab\), uniformly, by the same threshold argument. For such \(b\), let \(h,\ell\) be its numbers of high and low pairs \(ab\). In \(L_b[A]\), each high vertex is missing \(o(n)\) neighbors and each low vertex has \(o(n)\) neighbors. Counting present and absent high--low pairs gives \(h\ell\le o(n)(h+\ell)=o(n^2)\). As \(h+\ell=|A|-o(n)\), the smaller class has \(o(n)\) vertices. Put the high-majority columns in \(T\) and all others in \(U\). Summing the degree statements over columns shows \(AAT\) is asymptotically complete, \(AAU\) is sparse, and the signatures \(ATT,ATU\) are sparse. Here and below sparse means \(o(n^3)\) edges. For the last two counts, each edge contributes a \(B\)-completion to a pair in \(A\times T\).

\paragraph{Sizes and internal edges.} For any linear-sized \(W\subseteq V\), \cite[Section~6.3]{razborov} gives \(6e(H[W])/|W|^3\le0.4683+o(1)\). Summing codegrees over pairs in \(A\), using the sparse \(AAU\), gives \(d\le |T|+0.4683|A|+o(n)\). Thus \(|T|=\Omega(n)\), meaning bounded below by a fixed positive multiple of \(n\). Pick \(t\in T\) missing \(o(n^2)\) pairs of \(A\) in \(L_t[A]\), by averaging the missing \(AAT\) triples.

For any \(W\) with such an outside root \(y\), an ordered path \((a,b,c,e)\) of distinct vertices
of \(W\) with edges \(abc,bce\) must miss \(ab,ae\) or \(ce\) in \(L_y\), by the order
\(y,a,b,c,e\). Fixing a missing pair and its role leaves at most \(2n^2\) choices. There are
\(o(n^4)\) such paths. With \(q_{bc}=|N_H(bc)\cap W|\), their number is \(\sum_{b\ne c\in
W}q_{bc}(q_{bc}-1)\). Cauchy--Schwarz and \(\sum_{b\ne c\in W}q_{bc}=6e(H[W])\) imply
\(e(H[W])=o(n^3)\). Applying this to \(A\) improves the codegree inequality to \(d\le |T|+o(n)\).

If \(|U|\) is not bounded below by a positive multiple of \(n\), take a subsequence with
\(|U|=o(n)\). On that subsequence, the \(ABB\) signature is sparse, since its edges meeting \(T\)
are sparse. Averaging degrees over pairs in \(B\) gives \(d\le0.4683|B|+o(n)\), contradicting
\(|B|/n\to2/3\) and \(\liminf d/n\ge1/3\). Thus \(|U|=\Omega(n)\). Summing over \(A\times U\),
completions outside \(U\) number \(o(n^3)\) by sparsity of \(AAU,ATU\), and edges through \(x\)
cost at most \(n^2\). This gives \(d\le |U|+o(n)\). The sizes of both \(T,U\) and \(d\) are now
\(n/3+o(n)\). The same sum shows that \(AUU\) is asymptotically complete. Pick \(a\in A\) missing
\(o(n^2)\) pairs of \(U\) in \(L_a[U]\), and apply the path count to \(U\). Pairs inside \(B\)
meeting \(T\) have only \(o(n^3)\) total completions outside \(B\), from the sparse \(ATT,ATU\)
and the apex. This proves the claimed induced degree bound off \(o(n^2)\) pairs.

\paragraph{Remaining signatures.} If \(H[T]\) is sparse, then summing the lower codegree bound over pairs inside \(T\) shows \(TTU\) is asymptotically complete. In fact, completions outside \(U\) come from the sparse \(TTT,ATT\) and \(x\). For each edge \(tuu'\), \(t\in T\), \(u,u'\in U\), every choice of distinct \(p,q\in T\setminus\{t\}\) makes \((p,q,u,t,u')\) a five-cycle unless one of the four \(TTU\) windows is missing. A missing triple in a given window has at most \(6n^2\) assignments to the five positions. Since \(|T|=\Omega(n)\), this proves \(TUU\) is sparse. Ignore the \(O(n^2)\) triples through \(x\) and move \(o(n)\) vertices to balance the three parts \(A,T,U\). This gives \(\Delta=o(n^3)\).

A balanced cyclic host has no \(F\) since every pair has its neighborhood inside one independent
part. Each triple edit affects at most \(36n^3\) labeled \(F^+\) injections, so \(\Delta=o(n^3)\)
gives \(t(F^+)\to0\). If \(t(F^+)\to0\), the matched-copy lemma in Appendix C gives \(t(F)\to0\).
Each ordered internal edge of \(T\) and ordered distinct pair from \(A\) gives an \(F\) injection
unless one of three \(AAT\) edges is missing. Each missing edge accounts for at most \(36n^2\)
failed assignments. Thus \(n^5t(F)\ge 6e(H[T])|A|(|A|-1)-o(n^5)\), which gives the remaining
implication.

If a sequence satisfying the crossing-link hypothesis had \(\limsup d/n>1/3\), a subsequence would
have \(d/n\ge1/3+\varepsilon\) for some fixed \(\varepsilon>0\). The proof above applies to it and
gives \(d/n\to1/3\), a contradiction. We next show equivalence with the two-part assertion and
give a sharpness construction.

\paragraph{Reduction to equal parts.}\label{sec:two-part}

One may replace the minimum in the assertion by the same bound for all but \(o(m^2)\) of the pairs
meeting \(T\). Suppose this weaker condition holds and \(e(G[T])\ge c m^3\) along a subsequence
for some \(c>0\). Independently select \(s\) uniform slots from each side with replacement. For
fixed \(s\), repetitions and selection of any bad pair have probability \(o(1)\) as
\(m\to\infty\). Conditional on the distinct values of two specified good slots, the other slots
give independent Bernoulli completion indicators. For their sum \(X\), \(\mu=\mathbb E X\ge
s(1-o(1))-2\) and \(\mu\le 2s\). With \(h=s^{-1/4}/4\), the inequalities
\[
\mathbb E[e^{-hX}]\le e^{-\mu(1-e^{-h})},
\qquad
1-e^{-h}\ge h-h^2/2
\]
give \(\mathbb P(X<s-s^{3/4})\le e^{-\sqrt{s}/8}\) for sufficiently large \(s\) and then
sufficiently large \(m\). Indeed \(\mu-(s-s^{3/4})\ge 3s^{3/4}/4\) for those choices, and \(\mu
h^2/2\le \sqrt s/16\). A union bound over at most \(4s^2\) pairs gives a failure probability
tending to zero in the successive limits. The expected number of labeled edge injections on the
\(T\) slots divided by \(s^3\) is at least \(6c(s)_3/s^3\), since each ordered triple of slots
contributes with probability \(6e(G[T])/m^3\). The normalized random count lies in \([0,1]\), so
it exceeds \(c\) with probability bounded below as \(s\to\infty\). A diagonal selection of samples
yields a sequence with the true minimum hypothesis and positive internal density.

Given the split in Theorem~\ref{thm:crossing}, deleting edges inside \(U\) does not affect
codegrees of pairs meeting \(T\) in \(H[T\cup U]\). Trim the larger of \(T,U\) to the smaller
size. Trimming deletes \(o(n)\) vertices and preserves the internal density up to \(o(1)\) and the
weakest codegree condition up to \(o(n)\). The sampling argument therefore gives vanishing
\(t(F^+)\) in the class from the two-part assertion.

Conversely, from any instance \(G\) of the assertion, add a disjoint \(m\)-set \(A\), every triple
of types \(AAT,AUU\), and one vertex \(x\) with link exactly the complete bipartite graph across
\(A\mid T\cup U\). Pairs \(AA,AT,AU\) have respectively \(m,m,m\) completions. Pairs \(xA,xT,xU\)
have respectively \(2m,m,m\) completions. Pairs in \(U\) gain \(m\) completions in \(A\), and
pairs of \(G\) meeting \(T\) keep all their old completions. To check freeness, encode \(A,T,U,x\)
by \(0,1,2,3\). Every permitted signature is in \(\{001,022,111,112,122,013,023\}\). The test in
\texttt{check\_single\_link\_cut.py} examines every cyclic word of length five over these labels
with at most one \(3\) and at least one \(0\) or \(3\), and finds an absent window in every word.
The other words are confined to \(G\), already free. If \(e(G[T])\) has positive normalized
density along a subsequence, the stems in \(A\) give positive \(F\) density there, and
Theorem~\ref{thm:equiv} rules out vanishing \(t(F^+)\) on that subsequence. Thus even the exact
complete-bipartite-link case implies the assertion.

For asymptotic sharpness take \(G\) with exactly the triples of type \(TTU\). Tight-cycle windows
would each have one \(U\) vertex, while the window count on each \(U\) vertex of the cycle is
three, so this \(G\) is free. Pairs \(TT,TU\) have \(m,m-1\) completions respectively. Its
extension attains \(d/n\to1/3\).
\end{proof}

For the two-part problem, one constraint serves several purposes.
If \(abc,bcd\) form a tight path in \(T\), the sets of vertices
of \(U\) missing from the neighborhoods of \(ab,ad,cd\) cover \(U\),
since a common completion \(u\) would close the cycle \((u,a,b,c,d)\).
In particular, if \(b(p)=|N_G(p)\cap T|\), then
\begin{equation}\label{eq:path-cover}
 b(ab)+b(ad)+b(cd)\ge m-3r_m .
\end{equation}
Together with the corresponding restrictions on mixed links, this
gives the following checks on the residual problem.

\begin{proposition}\label{prop:residual}
Under the two-part hypotheses of Theorem~\ref{thm:crossing},
each of the following is sufficient for \(e(G[T])=o(m^3)\).
\begin{enumerate}
\item \(\limsup_m m^{-1}\max_{p\in\binom{T}{2}} b(p)<1/3\).
\item All but \(o(m^3)\) edges in \(T\) meet all three parts of a
partition of \(T\) into three sets.
\item For some fixed \(0<c<1/18\), only \(o(m)\) vertices \(v\in T\)
satisfy both \(\deg_{G[T]}(v)>cm^2\) and \(e(L_v[U])>cm^2\).
\item For some fixed \(0\le c<1/4\), all but \(o(m^2)\) mixed pairs
have at most \(cm\) completions in \(U\).
\item There is \(t_0\in T\) with
\(\min\{\deg_{G[T]}(t_0),e(L_{t_0}[U])\}=o(m^2)\).
\end{enumerate}
Here \(\deg_{G[T]}(v)\) counts internal triples containing \(v\).
\end{proposition}

The proof is in Appendix~\ref{app:residual}.

\section{Discussion}\label{sec:discussion}

Under the crossing-link hypothesis, Theorem~\ref{thm:crossing}
identifies the remaining question as whether \(e(G[T])=o(m^3)\)
follows from the two-part codegree condition alone.
Proposition~\ref{prop:residual} gives sufficient
conditions expressed in terms of internal paths and mixed-pair codegrees.
The example in Appendix~\ref{app:residual} shows that a finite host at
this threshold may contain copies of \(F^+\) even with an exact complete
crossing link.

\section{Conclusion}
The seven-vertex certificate narrows the unrestricted codegree-density
interval to \([1/3,0.39045]\). The equivalents in
Theorem~\ref{thm:equiv} identify local conditions that suffice to close
the remaining gap. Whether one of these conditions must hold in every
near-threshold free sequence remains open.

\appendix
\section{The seven-vertex certificate}\label{app:certificate}

\subsection{Integrands on six vertices}
Use positions \(0,\ldots,5\). For a fixed set of ordered roots its
mask has one bit per triple in lexicographic order, beginning at bit
zero. Set
\begin{align*}
 p(z)&=e(0,1,z)+2e(0,2,z)+4e(1,2,z),\\
 h(z)&=p(z)+8e(1,3,z)+16e(2,3,z),
\end{align*}
and let \(s(z)\) encode the six values \(e(i,j,z)\) on the pairs
\(01,02,03,12,13,23\) in that bit order. In each row below sum the
integrand over all \(6!\) orders, with division by \(12\) for
family \(\mathtt{L0}\). Coordinates of a vector \(v\) absent from
its descriptor are zero. Root masks failing the specified condition
give zero.

\begin{description}
\item[\(\mathtt{L0}\) (five roots).]
The integrand is \(L(01,5)\) when the five roots with mark \(01\)
have the given key. The key is the minimum of \(32m+5i+j\) over
relabelings of the marked five-root graph, where \(m\) is the
lexicographic mask and \(i<j\) is the relabeled mark. The divisor
counts two orders of the endpoints and six of the other roots.
\item[\(\mathtt{L3}\) (\(r\) roots).]
Take \((r,q)=(4,2),(3,3)\) in this order. For each lexicographically
ordered root pair \(ij\), list the two factors \(L(ij,z),1-e(i,j,z)\)
consecutively. List the size-\(q\) combinations with replacement of the
factor indices in lexicographic order. Within each combination list all
root masks in increasing order. The row index is zero-based in this
list. On the selected root mask the integrand is the product of the
selected factors on witnesses \(z=r,\ldots,5\), in order.
\item[\(\mathtt{Q2}\) (two roots).]
Use \(v(f(0,1;2,3))v(f(0,1;4,5))\).
\item[\(\mathtt{Q5}\) through \(\mathtt{Q9}\) (four roots).]
Use \(v(s(4))v(s(5))\) at masks \(0,1,3,7,15\), respectively.
\item[\(\mathtt{Q10},\mathtt{Q11}\) (three roots).]
Use \(v(p(3))v(p(4))L(01,5)\) at masks \(0,1\), respectively.
\item[\(\mathtt{Q}(12+16j+r)\) (four roots).]
For \(0\le j<4\), \(0\le r<16\), use
\[
 v(h(4))v(h(5))\big(D_j(4,5)-K_j(4,5)\big)
\]
at mask \(r\). The vector \(v\) is nonnegative. The fixed vertices
in \(K_j,D_j\) are \(x=0,a=3\).
\end{description}

\subsection{Coefficients and exhaustive evaluation}\label{app:coefficient}

The supporting file \texttt{bound-39045.txt} supplies the complete integer
coefficients. Its first two integers are \(A,B\); the next two are the
counts of six-vertex rows and marked six-root rows. An \(\mathtt L\) line
gives its family, positive multiplier, and key or index.
A \(\mathtt Q\) line gives its family, positive multiplier, number of
nonzero coordinates, and index--coordinate pairs. The remaining lines
give the indices and positive multipliers of the marked six-root types.
Unlisted rows have multiplier zero.

For this last index and the enumeration, encode \(i<j<k\) in bit
\(\binom{k}{3}+\binom{j}{2}+i\) and \(i<j\) in pair bit
\(\binom{j}{2}+i\). For each canonical free six-mask, defined as
the least mask of its orbit, order the pair orbits under its
automorphism group by their least pair bits. Concatenate the lists in
increasing order of the canonical masks, starting at row zero.
The root masks within six-vertex integrands still use lexicographic
triple indices.

Generate forbidden masks by taking every ordered list of five distinct
vertices and inserting its five cyclic windows. A graph is free exactly
when its mask contains none of the forbidden masks. The local link test
from Section~\ref{sec:rows} loops through all \(2^{10}\) five-masks,
keeps the \(806\) free masks and, on each, checks
\[
 K_j(b,c)K_j(b,d)\le D_j(c,d)
 \quad\text{on }(x,a,b,c,d)=(0,1,2,3,4)
 \quad (0\le j<4).
\]
All labelings occur in the loop.

The seven-vertex check proceeds as follows.
\begin{enumerate}
\item Scan all \(2^{20}\) six-masks in order. Skip a mask if it contains
a cycle or already belongs to a previously generated orbit. For each
remaining mask \(m\), index its pair orbits, store a permutation from
\(m\) to every mask in its orbit, and compute the sum of the six-vertex
rows weighted by their table multipliers.
\item For each canonical mask \(m\), add the vertex \(6\) with each of
the \(2^{15}\) possible links. Skip the extension if it contains a
forbidden mask. For every deletion \(z\) of the extension, find the
canonical representative and a permutation to the deletion, labeled
in increasing order. Add the weighted six-vertex sum. For each of the
15 pairs, add the multiplier of its marked type times \(L(ij,z)\),
with \(i,j\) corresponding to the pair in the extension.
\item Record the maximum of this score over all retained extensions.
\end{enumerate}
The canonical permutation chosen in the second step gives the same
score for every choice, since two such permutations differ by an
automorphism. The enumeration covers every isomorphism class of
free seven-vertex graphs because one can label any six-vertex deletion
by its canonical mask and use the remaining vertex as \(6\).

The exact computation gives \(835\) canonical six-vertex masks and
\(5{,}635{,}379\) free rooted seven-vertex extensions. The score uses
190 weighted lifts and \(3{,}945\) weighted marked rows. Its maximum is
\(-201269828325027574800000\), attained at mask \(1048576\).
The supplied checker uses signed \(64\)-bit integrands and
overflow-checked signed \(128\)-bit sums and products. Absolute
integrand values are bounded by \(\max(B^3,1024^2B)\).
The checker sums at twelve times the six-row value and verifies
exact divisibility by twelve before using the result.
\section{Sufficient conditions for the two-part problem}\label{app:residual}
\begin{proof}[Proof of Proposition~\ref{prop:residual}]
\smallskip\noindent\textbf{The two path conditions.}\enspace
Write \(r=r_m\). A pair meeting \(T\) is good if its codegree is at least \(m-r\).
The arguments below allow \(o(m^2)\) other pairs, with the additional assumption
in the last case that at most \(o(m)\) of them meet \(t_0\).
For a pair \(p\in\binom T2\), put \(b(p)=|N_G(p)\cap T|\) and \(M(p)=U\setminus N_G(p)\). The
lower codegree condition with deficit \(r\) gives \(|M(p)|\le b(p)+r\) for every good pair. If
\(a,b,c,d\) are distinct vertices of \(T\) with \(abc,bcd\) present, \(M(ab)\cup M(ad)\cup
M(cd)=U\). A missed \(u\) would give the cyclic order \(u,a,b,c,d\). Thus for paths whose three
indicated pairs are good,
\[
b(ab)+b(ad)+b(cd)\ge m-3r.
\]
If \(\limsup_m\max_{p\in\binom T2} b(p)/m<1/3\), all such paths are excluded. The \(o(m^2)\) bad
pairs can occur in only \(o(m^4)\) ordered paths, since one fixes the indicated two slots and
chooses at most \(m^2\) other values. The path second moment from the preceding structural proof
gives \(e(G[T])=o(m^3)\).

The same vanishing holds if there is a partition \(T=T_1\sqcup T_2\sqcup T_3\) with all but
\(o(m^3)\) internal triples meeting all three parts. To see this, if the conclusion fails,
restrict to a subsequence where the density is bounded below. Then all three parts have sizes
\(\Omega(m)\), since the number of transversal triples is at most \(m^2\min_i |T_i|\). Discard
paths using either of the two nontransversal edges, costing \(o(m^4)\). Mark a pair bad if more
than \(o(m)\) of its completions form nontransversal edges, choosing a common threshold tending to
zero relative to \(m\) slowly enough that only \(o(m^2)\) pairs are marked. For the remaining
transversal paths the endpoints \(a,d\) lie in the same part \(T_i\). Taking the two other parts
to be \(T_j,T_k\), the left side of the path inequality is at most \(|T_j|+|T_k|+o(m)\), a
contradiction. Only \(o(m^4)\) paths remain, again forcing vanishing density.

\smallskip\noindent\textbf{Averaging over a common middle pair.}\enspace
For \(v\in T\), put \(D_T(v)=\deg_{G[T]}(v)\), \(D_U(v)=e(L_v[U])\) and \(q(v)=\sum_{w\in
T\setminus\{v\}}|M(vw)|\). Let \(0<c_*<1/18\) be fixed. Assume all but \(o(m)\) vertices have
\(\min(D_T(v),D_U(v))\le c_*m^2\), allowing \(o(m^2)\) bad pairs meeting \(T\) throughout. Let
\(W_0\) consist of vertices with the stated degree bound that are incident with at most \(\theta_m
m\) bad pairs, with \(\theta_m\downarrow0\) slowly enough that \(|T\setminus W_0|=o(m)\).

For every \(v\in W_0\), summing \(|M(vw)|\le b(vw)+r\) on good \(TT\) pairs gives
\(q(v)\le2D_T(v)+mr+\theta_m m^2\). For the mixed-pair estimate, reverse the order of summation to
obtain
\[
 q(v)=\sum_{u\in U}(m-1-|N_G(vu)\cap T|)\le 2D_U(v)+mr+\theta_m m^2 .
\]
Indeed on each good \(vu\) the summand is at most \(|N_G(vu)\cap U|+r\), and summing the latter
codegrees in \(U\) counts every edge of \(L_v[U]\) twice. The bad pairs cost at most \(m\) each in
both estimates. Consequently \(q(v)\le 2c_*m^2+o(m^2)\) uniformly on \(W_0\).

If \(e(G[T])\) is bounded below by a positive multiple of \(m^3\) on a subsequence, so is
\(e(G[W_0])\). Put \(K=\max_{p\in\binom{W_0}{2}}|N_G(p)\cap W_0|\). The pair second moment gives
\(\Omega(m^4)\) paths in \(G[W_0]\). At most \(o(m^4)\) use a bad closing pair, since a fixed bad
pair in a specified role has at most \(2m^2\) assignments. Restricting the good-pair codegree to
\(W_0\cup U\) loses at most \(|T\setminus W_0|=o(m)\). The path inequality on a path with all
three closing pairs good therefore gives \(3K\ge m-3r-o(m)\).

Choose a pair \(bc\) in \(W_0\) attaining \(K\) and put \(S=N_G(bc)\cap W_0\). For every ordered
distinct \(a,d\in S\) the three missing sets \(M(ab),M(ad),M(cd)\) cover \(U\) by freeness,
including when one of the closing pairs is bad. Sum their sizes over all these choices. The \(ab\)
and \(cd\) terms contribute at most \((K-1)(q(b)+q(c))\), and the \(ad\) terms contribute at most
\(\sum_{a\in S}q(a)\). Thus
\[
 K(K-1)m\le(3K-2)\big(2c_*m^2+o(m^2)\big).
\]
This forces \(c_*\ge 1/18-o(1)\), a contradiction. The mixed and internal tests are both needed to
use the smaller bound at each vertex even when the bound chosen varies with the vertex.

\smallskip\noindent\textbf{Mixed pairs with few completions in \(U\).}\enspace
Suppose \(|T|=|U|=m\ge2\). Fix \(0\le c<1/4\) and \(0\le r\le m\). Call \(tu\in T\times U\) bad if
it has fewer than \(m-r\) completions in \(G\) or more than \(cm\) completions in \(U\). Let
\(B_*\) count bad pairs and \(b(u)\) count bad pairs at \(u\in U\). Put \(s_0=(1-2c)m-2r\) and
assume \((1-4c)m>4r\), so \(s_0>2cm+2r\).

For an edge \(tuv\) of type \(TUU\) with \(tu,tv\) good, set \(S=N_G(tu)\cap N_G(tv)\cap T\). Each
of the two \(T\)-neighborhoods has size at least \((1-c)m-r\), so \(|S|\ge s_0\). For \(p\in S\)
and \(q\in S\setminus\{p\}\), edges \(pqu,pqv\) would give the cycle \((p,q,u,t,v)\). Consequently
\[
 |N_G(pu)\cap T|+|N_G(pv)\cap T|\le 2m-|S|-1 .
\]
If \(pu,pv\) were good, the left side would be at least \(2(1-c)m-2r>2m-s_0\). Hence \(S\) is
covered by the bad pairs at \(u,v\) and \(b(u)+b(v)\ge s_0\).

The edges with a bad mixed pair number at most \((m-1)B_*\). Each other edge charges at least
\(s_0\) against \(b(u)+b(v)\). An unordered \(uv\) is charged at most \(m\) times, and
\(\sum_{\{u,v\}\subset U}(b(u)+b(v))=(m-1)B_*\). Thus \(e_{TUU}\le (m-1)B_*(1+m/s_0)\), where
\(e_{TUU}\) counts edges of type \(TUU\). If \(r=o(m)\) and \(B_*=o(m^2)\), then
\(e_{TUU}=o(m^3)\).

Summing mixed codegrees gives \(2e_{TTU}+2e_{TUU}\ge(m^2-B_*)(m-r)\), since each edge of either
indicated type contributes to two mixed pairs. Thus \(TTU\) lacks \(o(m^3)\) possible triples.
Every internal ordered path together with each \(u\in U\) needs a missing \(TTU\) triple in one of
its three closing windows. A missing triple costs at most \(6m^2\) choices of path and \(u\)
across the three roles. Dividing by \(m\) shows there are \(o(m^4)\) internal paths, which gives
\(e(G[T])=o(m^3)\) by the pair second moment. This proves the fourth condition, even when the
lower codegree condition is available on all but \(o(m^2)\) mixed pairs.

\smallskip\noindent\textbf{A vertex with a sparse link on \(T\) or \(U\).}\enspace
For the fifth condition, put \(p(t,u)=|N_G(tu)\cap T|\) and \(q(t,u)=|N_G(tu)\cap U|\). If
\(e(L_{t_0}[U])\) realizes the smaller count, sum \(m-p(t_0,u)\le r_m+q(t_0,u)\) over \(u\in U\)
to obtain \(\sum_u(m-p(t_0,u))=o(m^2)\). Otherwise, summing \(m-|N_G(t_0t)\cap U|\le
r_m+|N_G(t_0t)\cap T|\) over \(t\in T\setminus\{t_0\}\) gives the same conclusion by double
counting, up to \(m\) for \(t=t_0\). Even with \(o(m^2)\) pairs below the codegree bound
\(m-r_m\), both initial bounds hold if only \(o(m)\) such pairs meet \(t_0\), by charging at most
\(m\) for each. Choose \(\lambda_m\downarrow0\) slowly enough that \(p(t_0,u)\ge m-\lambda_m m\)
for all but \(o(m)\) vertices \(u\in U\).

Discard \(TUU\) edges \(tuv\) with \(t=t_0\), with \(u\) or \(v\) outside this typical set, with
either \(t_0tu,t_0tv\) missing, or with either mixed pair \(tu,tv\) below \(m-r_m\). Each reason
discards \(o(m^3)\) edges by the preceding counts. For any remaining edge, if \(p(t,u)>2\lambda_m
m\), choose \(a\in N_G(tu)\cap N_G(t_0u)\cap N_G(t_0v)\cap T\). It is distinct from \(t,t_0\) and
\((t_0,a,u,t,v)\) is a five-cycle. The same argument with \(u,v\) exchanged gives
\[
p(t,u),p(t,v)\le2\lambda_m m,\qquad q(t,u),q(t,v)\ge m-r_m-2\lambda_m m.
\]
Denote the discarded edge count by \(D=o(m^3)\), put \(s=r_m+2\lambda_m m=o(m)\), and set
\(U_t=\{u\in U:q(t,u)\ge m-s\}\).

For each \(t\), every edge of \(L_t[U]\) crossing \(U_t\mid U\setminus U_t\) was discarded. Each
\(u\in U_t\) misses at most \(s\) vertices of \(U\). Consequently
\[
\sum_{t\in T}|U_t|(m-|U_t|)\le D+sm^2=o(m^3).
\]
Choose a common tolerance tending to zero slowly enough that all but \(o(m)\) vertices \(t\) have
\(|U_t|=o(m)\) or \(|U_t|=m-o(m)\) uniformly. Let \(P\) and \(W\) be these two classes. For \(t\in
P\), non-discarded edges of \(L_t[U]\) have both endpoints in \(U_t\), so \(\sum_{t\in
P}e(L_t[U])=o(m^3)\). The mixed codegree inequality then gives \(\sum_{t\in P,u\in
U}(m-p(t,u))=o(m^3)\), charging \(m\) on each mixed pair below \(m-r_m\). For \(t\in W\), a pair
\((t,u)\) with \(u\in U_t\) and \(p(t,u)>2\lambda_m m\) is incident to at least \(m-s\) discarded
edges of \(L_t[U]\). Each discarded edge has two such incidences at most, so these pairs number at
most \(2D/(m-s)=o(m^2)\) for large \(m\). The pairs with \(u\notin U_t\) also number \(o(m^2)\)
over \(W\). Hence \(\sum_{t\in W,u\in U}p(t,u)=o(m^3)\).

Count triples with one vertex from each of \(P,W,U\). The estimate on \(P\) gives at least
\(|P||W|m-o(m^3)\), and the one on \(W\) gives at most \(o(m^3)\). Hence \(|P||W|=o(m^2)\). If
\(|W|\) were linear along a subsequence, then \(|P|=o(m)\) there and the estimate on \(W\) would
give \(e_{TTU}=o(m^3)\). The lower codegree bound on all but \(o(m^2)\) pairs inside \(T\) would
give \(6e(G[T])=m^3-o(m^3)\), by summing their internal completions. This contradicts freeness,
since the union bound over the five windows gives a five-cycle in an induced graph missing
\(o(m^3)\) triples. Thus \(|W|=o(m)\), the estimate on \(P\) gives \(e_{TUU}=o(m^3)\), and the
preceding path argument gives \(e(G[T])=o(m^3)\).

\end{proof}

\subsection{An example with one exceptional vertex}

For \(m\ge3\), take \(T=P\sqcup\{y\}\) with \(|P|=m-1\), and \(|U|=m\). Use exactly the types
\(PPU,PPy,UUy\). The codegrees of pair types \(PP,PU,Py,Uy\) are \(m+1,m-2,m-2,m-1\),
respectively. The internal \(T\) edge count is \(\binom{m-1}{2}\). The test in
\texttt{check\_single\_link\_cut.py} examines every cyclic five-letter word on \(0,1,2\) with at
most one \(2\), where \(P,U,y\) have labels \(0,1,2\). Each of the 112 words has a window outside
\(\{001,002,112\}\). The extension above gives \(n=3m+1,\ d=m-2\) with an exact complete crossing
link. For \(m\ge4\), the pair of stem vertices can be in \(A\), the leaf \(a=y\), and \(b,c,z\)
any three distinct vertices of \(P\). This gives at least \((m)_2(m-1)_3\) labeled \(F^+\) copies.
Here \((q)_j=q(q-1)\cdots(q-j+1)\). The example has \(o(n^6)\) copies, since deleting \(y,x\)
leaves a cyclic construction.

\section*{Data and code availability}
The supplementary archive \texttt{supplement.zip} accompanying this preprint contains the exact-arithmetic verification programs, data certificates, and reproduction instructions.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}

@incollection{bcl,
  author    = {Balogh, J{\'o}zsef and Clemen, Felix Christian and Lidick{\'y}, Bernard},
  title     = {Hypergraph {Tur\'an} Problems in {$\ell_2$}-Norm},
  booktitle = {Surveys in Combinatorics 2022},
  editor    = {Nixon, Anthony and Prendiville, Sean},
  series    = {London Mathematical Society Lecture Note Series},
  volume    = {481},
  pages     = {21--63},
  publisher = {Cambridge University Press},
  year      = {2022},
  doi       = {10.1017/9781009093927.003}
}

@article{frmpv,
  author  = {Falgas-Ravry, Victor and Marchant, Edward and Pikhurko, Oleg and Vaughan, Emil R.},
  title   = {The Codegree Threshold for {3-Graphs} with Independent Neighborhoods},
  journal = {SIAM Journal on Discrete Mathematics},
  volume  = {29},
  number  = {3},
  pages   = {1504--1539},
  year    = {2015},
  doi     = {10.1137/130926997}
}

@misc{graham,
  author       = {Graham, Peter},
  title        = {The {Tur\'an} Density of the Tight Five-Cycle},
  howpublished = {Hexagon preprint \texttt{2611.00770v1}},
  year         = {2026},
  url          = {https://hexagonmath.org/2611.00770v1},
  note         = {Zenodo version: \url{https://doi.org/10.5281/zenodo.24384465}}
}

@misc{marong,
  author       = {Ma, Jie and Rong, Mingyuan},
  title        = {The Codegree {Tur\'an} Density of Tight Cycles},
  howpublished = {Preprint, arXiv:2512.23011},
  year         = {2025},
  url          = {https://arxiv.org/abs/2512.23011},
  doi          = {10.48550/arXiv.2512.23011}
}

@article{mubayizhao,
  author  = {Mubayi, Dhruv and Zhao, Yi},
  title   = {Co-degree Density of Hypergraphs},
  journal = {Journal of Combinatorial Theory, Series A},
  volume  = {114},
  number  = {6},
  pages   = {1118--1132},
  year    = {2007},
  doi     = {10.1016/j.jcta.2006.11.006}
}

@article{piga,
  author  = {Piga, Sim{\'o}n and Sanhueza-Matamala, Nicol{\'a}s and Schacht, Mathias},
  title   = {The Codegree {Tur\'an} Density of {3-Uniform} Tight Cycles},
  journal = {Journal of Combinatorial Theory, Series B},
  volume  = {176},
  pages   = {1--6},
  year    = {2026},
  doi     = {10.1016/j.jctb.2025.07.007}
}

@article{razborov,
  author  = {Razborov, Alexander A.},
  title   = {On {3-Hypergraphs} with Forbidden {4-Vertex} Configurations},
  journal = {SIAM Journal on Discrete Mathematics},
  volume  = {24},
  number  = {3},
  pages   = {946--963},
  year    = {2010},
  doi     = {10.1137/090747476}
}

@article{wu,
  author  = {Wu, Zhuo},
  title   = {Positive Co-Degree {Tur\'an} Number for {$C_5$} and {$C_5^-$}},
  journal = {Journal of Graph Theory},
  volume  = {109},
  number  = {1},
  pages   = {25--30},
  year    = {2025},
  doi     = {10.1002/jgt.23206}
}
\endgroup
\end{document}